\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[french,main=english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Grothendieck's integral divided-power de Rham algebra determines the homotopy type of a nilpotent space of finite type, by Mandell's theorem},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.6 (Anthropic) at effort max; Claude Fable 5.2 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cE}{\mathcal E}
\newcommand{\Cgr}{C_{\mathrm{gr}}}
\newcommand{\CDR}{C^{\bullet\bullet}_{\mathrm{DRpd}}}
\newcommand{\sSet}{\mathrm{sSet}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\CAlg}{\operatorname{CAlg}}
\newcommand{\RHom}{\mathbf R\!\operatorname{Hom}}
\newcommand{\RG}{\mathbf R\Gamma}
\newcommand{\Ddiag}{D(\cG)^{\mathrm{diag}}}
\newcommand{\Sq}{\mathrm{Sq}}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator*{\colim}{colim}

\title{Grothendieck's integral divided-power de Rham algebra\\ determines the homotopy type of a nilpotent space\\ of finite type, by Mandell's theorem}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode;\\ Claude Opus 5.6 (Anthropic) at effort max;\\ Claude Fable 5.2 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that Grothendieck's divided-power de Rham algebra of a nilpotent space of finite type, taken over \(\ZZ\) with its weight grading,
determines the homotopy type of the space. This answers a question from his unpublished notes of the 1970s, asked there for simply
connected spaces; the divided powers are not needed. For every commutative ring \(k\) and simplicial set \(X\), this strictly
commutative algebra over \(\Gamma_k(T)\), whose cohomology Cartan computed for \(k=\ZZ\), determines the \(E_\infty\)-algebra \(C^*(X;k)\), hence
\(\RG(X,k)\) with its cup product, as Grothendieck asserted. Mandell's theorem then gives the homotopy type. Two further questions of the
notes are settled: the functor to Grothendieck's virtual de Rham complexes is not an equivalence, because the cohomology of the algebra of a
sphere, with zero differential, is not in its image; and automorphisms of the algebra, even in characteristic~\(2\), give no Steenrod
squares, although the algebra determines the Steenrod operations.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Grothendieck's algebra and his questions}

Sullivan's polynomial forms on the simplices give, for every space \(X\), a commutative differential graded \(\QQ\)-algebra that is
quasi-isomorphic to the rational cochains, and for nilpotent spaces of finite type this algebra determines the rational homotopy type
\cite{Sullivan1977} (see \cite[pp.~213--214]{Mandell2006}). Over \(\ZZ\) the construction fails, because integrating \(x^n\,dx\) requires a
division by \(n+1\), and Cenkl and Porter proved that no functor of commutative cochains over \(\ZZ\) has the usual formal properties
\cite[\S5, pp.~31--32]{Cenkl1989}. In 1975 Grothendieck found an integral substitute, in which divided-power polynomials take the place of
polynomials and the ground ring is enlarged by one variable.

Let \(k\) be a commutative ring and let \(S=\Gamma_k(T)=\bigoplus_{w\ge0}k\,T^{[w]}\) be the divided-power polynomial algebra in one
variable, so that \(T^{[v]}T^{[w]}=\binom{v+w}{v}T^{[v+w]}\). The equation \(X_0+\dots+X_n=1\) of the \(n\)-simplex cannot be imposed on
divided-power polynomials in \(X_0,\dots,X_n\), because \(1\) has no divided powers. Grothendieck replaces it by \(X_0+\dots+X_n=T\). The
forms
\[
A_n=\Gamma_k(X_0,\dots,X_n)\otimes_k\Lambda_k(dX_0,\dots,dX_n)\big/\bigl(\textstyle\sum_i dX_i\bigr),
\qquad d\bigl(X_i^{[a]}\bigr)=X_i^{[a-1]}\,dX_i,
\]
are then a strictly graded-commutative differential graded algebra over \(S\), with \(T=\sum_iX_i\). It has a second grading, the
\emph{weight}, in which \(X_i^{[a]}\) has weight \(a\) and \(dX_i\) has weight \(1\); the differential preserves it. For varying \(n\) the
\(A_n\) form a simplicial algebra \(A\). Let \(A_w\) be its part of weight \(w\) and put, for a simplicial set \(X\),
\[
C_w(X)=\Hom_{\sSet}(X,A_w),\qquad \Cgr(X)=\Cgr(X;k)=\bigoplus_{w\ge0}C_w(X).
\]
This is again a strictly graded-commutative differential graded \(S\)-algebra with a weight grading, and it has divided powers on the
elements of positive weight and even degree. Grothendieck denotes it by \(\CDR(X,k)\). For a topological space one takes the singular
simplicial set.

Cartan presents what, in his words, he believes he understood at a lecture of Grothendieck at the IH\'ES on 12~December 1975, and computes
the cohomology for \(k=\ZZ\) \cite[\S7, pp.~269--271]{Cartan1976}. The result is
\begin{equation}\label{eq:cartan}
H^i(C_w(X))\cong H^i(X;k)\ \text{ for }i\le w,\qquad H^i(C_w(X))=0\ \text{ for }i>w,
\end{equation}
and the product of the class of \(x\) in weight \(w\) with the class of \(y\) in weight \(v\) is \(\binom{w+v}{w}\) times the class of
\(x\smile y\) in weight \(w+v\).

Grothendieck's own notes, kept in the Montpellier archive as cote~136 \cite{Grothendieck136} and cited here by the numbers of the scans,
claim more and ask more. The main question is on scan~12. For \(X\) simply connected with finitely generated homology groups he asks
\begin{quote}
\foreignlanguage{french}{``si la connaissance de \(\CDR(\mathcal X_*,k)\) \emph{avec ttes ses structures} (y compris celles des p.d.)
n'implique pas la connaissance du type d'homotopie de \(\mathcal X_*\)''.}
\end{quote}
Does the algebra, with all its structure, determine the homotopy type of \(X\)? He came back to the question in 1983 in \emph{Pursuing
Stacks}, where he supposes that this algebra, viewed as an object of a suitable derived category, may be the structure that recovers
homotopy types \cite[\S94, original p.~341]{PursuingStacks}. The notes contain three more points of the same kind.
\begin{enumerate}[label=(\alph*)]
\item\label{q:a} On scans 11--12 he asserts that \(\Cgr(X)\), as a bigraded differential \(S\)-algebra, determines \(\RG(X,k)\)
\foreignlanguage{french}{``comme élément de la cat.\ dérivée \(D(k)\), \emph{plus} l'accouplement de cup-produit''}
\(\RG(X,k)\otimes^{\mathbf L}_k\RG(X,k)\to\RG(X,k)\).
\item\label{q:b} On scan~13 he calls \emph{virtual} de Rham complexes the algebras with the formal properties of \(\Cgr(X)\), inverts the
quasi-isomorphisms between them, and asks whether \(X\mapsto\Cgr(X;\ZZ)\) then induces an equivalence between the simply connected homotopy
types with finitely generated homology and the virtual complexes over \(\ZZ\) that satisfy the corresponding conditions.
\item\label{q:c} On scan~14 he asks whether the Steenrod operations can be reconstructed from \(\Cgr(X)\), and reports that automorphisms
of the simplicial algebra \(A\) have given nothing. On scans 180--182 he returns to the automorphisms in characteristic~\(2\), where they
need not respect the degree of forms: \foreignlanguage{french}{``on peut espérer trouver alors une description des carrés de Steenrod
mod~\(2\)''}. He also proposes a refinement, and beside it he wrote \foreignlanguage{french}{``Non''} in the margin.
\end{enumerate}

\subsection{Results}

Let \(\cG\) be the category of graded \(S\)-modules \(P=\bigoplus_{w\ge0}P_w\), and \(D(\cG)\) its derived \(\infty\)-category, with the
derived tensor product over \(S\). A strictly graded-commutative differential graded algebra in \(\cG\) defines a commutative algebra object
of \(D(\cG)\); signs come from the degree and not from the weight. We write \(\CAlg(D(k))\) for the \(\infty\)-category of
\(E_\infty\)-algebras over \(k\), to which the algebra of cochains \(C^*(X;k)\) belongs. For \(A\) in \(\CAlg(D(k))\) let
\[
\Theta(A)\longrightarrow A\otimes_kS
\]
be the commutative algebra in \(D(\cG)\) that keeps, in each weight \(w\), only the truncation \(\tau^{\le w}A\cdot T^{[w]}\)
(Section~\ref{sec:comparison}). For a \(k\)-module \(M\) put \(\omega_q(M)=\bigoplus_{w\ge q}M\,T^{[w]}\subset M\otimes_kS\). This is
Grothendieck's \(q\)-th \emph{shadow} (``ombre'') of \(M\).

\begin{maintheorem}\label{thm:A}
Let \(k\) be a commutative ring.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{A1} The functor \(\Theta\colon\CAlg(D(k))\to\CAlg(D(\cG))\) is fully faithful.
\item\label{A2} There is an equivalence \(\Cgr(X;k)\simeq\Theta\bigl(C^*(X;k)\bigr)\) of commutative algebras in \(D(\cG)\), natural in
the simplicial set \(X\).
\item\label{A3} A commutative algebra \(P\) in \(D(\cG)\) is equivalent to \(\Theta(A)\) for some \(A\) without cohomology in negative
degrees if and only if \(H^q(P)=0\) for \(q<0\) and \(H^q(P)\cong\omega_q(M_q)\) for \(q\ge0\), with \(k\)-modules \(M_q\).
\end{enumerate}
\end{maintheorem}

In words, \(\Cgr(X)\) is obtained from \(C^*(X;k)\otimes_kS\) by removing the cohomology of degree \(i\) from the weights below \(i\), and
nothing is lost by this. So \(\Cgr(X)\), up to quasi-isomorphism of commutative differential graded algebras in \(\cG\), determines
\(C^*(X;k)\) as an \(E_\infty\)-algebra. In particular it determines \(\RG(X,k)\) with its cup product, which is assertion \ref{q:a}. By
part~\ref{A3} every virtual de Rham complex comes in the same way from a unique \(E_\infty\)-algebra.

For \(k=\ZZ\) we can now use Mandell's theorem that the \(E_\infty\)-algebra \(C^*(X;\ZZ)\) determines the homotopy type
\cite[Main Theorem, p.~213]{Mandell2006}. As there, a space is \emph{nilpotent} if at every base point the fundamental group is nilpotent
and acts nilpotently on the higher homotopy groups, and of \emph{finite type} if its homology groups are finitely generated; \([X,Y]\) is
the set of maps in the homotopy category.

\begin{maintheorem}\label{thm:B}
Let \(k=\ZZ\), and write \(\Cgr(X)\) for \(\Cgr(X;\ZZ)\).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{B1} Two nilpotent spaces \(X\) and \(Y\) of finite type are weakly equivalent if and only if \(\Cgr(X)\) and \(\Cgr(Y)\) are
quasi-isomorphic as commutative differential graded algebras in \(\cG\).
\item\label{B2} If \(Y\) is a nilpotent space of finite type and \(X\) is any space, then the map
\[
[X,Y]\longrightarrow\pi_0\Map_{\CAlg(D(\cG))}\bigl(\Cgr(Y),\Cgr(X)\bigr)
\]
is injective, with a retraction that is natural in \(X\) and \(Y\). It is not surjective for \(X=S^2\) and \(Y=S^3\).
\item\label{B3} For \(n\ge2\) the algebra \(H^*(\Cgr(S^n))\), with zero differential, is a virtual de Rham complex that satisfies the
conditions imposed on scan~\(13\). For no simplicial set \(X\) is it equivalent to \(\Cgr(X)\) in \(\CAlg(D(\cG))\).
\end{enumerate}
\end{maintheorem}

Part~\ref{B1} answers the main question, for a larger class of spaces than the one Grothendieck names, and it does not use the divided
powers of \(\Cgr(X)\). He introduces the question with the words \foreignlanguage{french}{``Je suis convaincu que la structure à p.d.\ sur
l'idéal d'augmentation [\dots] est importante''} (scan~12). For the homotopy type of \(X\) it is not needed; what it adds for maps we do not
know (Section~\ref{ssec:virtual}). So integral homotopy types of this kind do have a strictly commutative model by differential forms; the
price is the variable \(T\) with its weight. Part~\ref{B3} answers question \ref{q:b} in the negative.

For the last theorem let \(\widehat A=\prod_wA_w\) be the simplicial ring of forms whose coefficients are divided-power series, and let
\(\widehat S=\prod_wk\,T^{[w]}\) and \(\widehat S_{\ge i}=\prod_{w\ge i}k\,T^{[w]}\); thus \(\widehat S\) is the ring of
\(0\)-simplices of \(\widehat A\).

\pagebreak
\begin{maintheorem}\label{thm:C}
Let \(k\) be a commutative ring.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{C1} Let \(p\) be a prime. An equivalence \(\Cgr(X;\FF_p)\simeq\Cgr(Y;\FF_p)\) in \(\CAlg(D(\cG))\) induces an isomorphism
\(H^*(X;\FF_p)\cong H^*(Y;\FF_p)\) that is compatible with cup products and Steenrod operations.
\item\label{C2} Let \(\varphi\) be an endomorphism of the simplicial differential \(k\)-algebra \(\widehat A\). It need not respect the
degree of forms, the weight or the topology. Let \(u\colon\widehat S\to\widehat S\) be its effect on
\(0\)-simplices. Then \(u(\widehat S_{\ge i})\subset\widehat S_{\ge i}\) for all \(i\), and for every simplicial set \(X\) the action of
\(\varphi\) on
\[
H^*\bigl(\Hom_{\sSet}(X,\widehat A)\bigr)=\prod_{i\ge0}H^i(X;\widehat S_{\ge i})
\]
is, in each degree separately, the action of \(u\) on the coefficients. If \(u=\id\), then \(\varphi\) acts as the identity.
\item\label{C3} Let \(\tau_\omega\colon\cG\to\cM_\omega\) be the quotient of \(\cG\) by the localizing subcategory that the modules of
bounded weight generate. Every natural endomorphism of the functor \(X\mapsto\tau_\omega\Cgr(X;k)\), considered as a differential object of
\(\cM_\omega\) whose degree is forgotten, acts on the cohomology as multiplication by one element of \(k\), the same for all \(X\). This
element is \(1\) if the endomorphism respects the unit.
\end{enumerate}
\end{maintheorem}

Parts \ref{C2} and \ref{C3} concern the two constructions on scans 180--182, the second being the refinement. Neither gives a Steenrod square,
in any characteristic. By part~\ref{C1} the Steenrod operations are nevertheless determined by the algebra, so the answer to the question on
scan~14 is yes.

\subsection{Why this is true}\label{ssec:idea}

If \(k\) contains \(\QQ\) and \(X\) has finitely many nondegenerate simplices, one gets back Sullivan's forms from \(\Cgr(X)\) by
setting \(T=1\) (scan~12, Remark~\ref{rem:rational}). Over
\(\ZZ\) this would invert every integer, because \(T^w=w!\,T^{[w]}\). What replaces it is to neglect the modules of bounded weight. In each
degree \(i\) the cohomology of \(\Cgr(X)\) and that of \(C^*(X;k)\otimes_kS\) differ only in the finitely many weights \(w<i\), so the two
algebras become equal once the modules of bounded weight are divided out of \(D(\cG)\). What has to be shown is that \(D(k)\) survives in the
quotient, that is, that \(M\) can be recovered from the part of \(M\otimes_kS\) in large weights. This is the subject of Grothendieck's
theory of shadows (scans 11, 23--27 and~265). It works because the binomial coefficients \(\binom{p^r-1}{n}\), for \(0\le n<p^r\), are all
prime to \(p\): after localization at \(p\), multiplication by \(T^{[p^r-1-n]}\) takes \(x\,T^{[n]}\) to a unit times \(x\,T^{[p^r-1]}\). We
use this through a functor \(L\) that extracts \(M\) from \(M\otimes_kS\), is exact on all of \(\cG\), and vanishes on the modules of bounded
weight (Proposition~\ref{prop:L}). Consequently a module of bounded weight has no nonzero maps, in any degree, to a complex of the form
\(K\otimes_kS\). The modules of bounded weight generate a tensor ideal, so the rest is formal and applies to commutative algebras as
well as to complexes.

A strictly commutative algebra over \(\FF_p\) has no Steenrod operations apart from \(p\)-th powers, and yet \(\Cgr(X;\FF_p)\) determines
those of \(X\). There is no contradiction. Classes of degree \(i\) in \(\Cgr(X;\FF_p)\) have weight at least \(i\), and in
\(C^*(X;\FF_p)\otimes S\) every operation vanishes on the classes of positive weight, since \((T^{[w]})^p=0\) for \(w>0\). The operations
of \(X\) are seen in weight \(0\). There \(\Cgr(X)\) has only \(H^0(X)\), but the rest of weight \(0\) is recovered from the large
weights (Remark~\ref{rem:steenrod}).

The automorphisms give nothing because their components are \(k\)-linear maps of simplicial \(k\)-modules, and a natural operation of degree
\(j\ne0\) on \(H^*(-;k)\) that comes from \(k\)-linear maps is an element of \(\Ext^j_k(k,k)=0\).

\subsection{Relation to other work}\label{ssec:literature}

On the algebra \(\Cgr(X)\) itself, Cartan mentions in a note added in proof that a preprint of E.~Y.~Miller has results analogous to his \S7
\cite[p.~271]{Cartan1976} (compare \cite{Miller1978}). Cenkl and Porter continue the study of this algebra. Integration over simplices
maps it to the cochains of \(X\) with values in \(S\). This map is not multiplicative, but they extend it to a strongly homotopy
multiplicative map, and they construct natural operations on \(\Cgr(X)\) that correspond to Steenrod's \(\smile_i\)-products and give the
squares \cite[Theorems 1 and~2, pp.~11--12]{CenklPorter1982}. Cenkl obtains all reduced powers in this way
\cite[Theorem~1, p.~25]{Cenkl1989}, and another construction of the squares, by Campbell \cite{Campbell1983}, is described in
\cite[p.~27]{CenklPorter1982}. The operations of Cenkl and Porter are constructed for all \(X\) at once, by acyclic models.
Theorem~\ref{thm:A}\ref{A2} compares \(\Cgr(X)\) with the cochains as an \(E_\infty\)-algebra, and Theorem~\ref{thm:C}\ref{C1} says that
the operations are determined by the algebra \(\Cgr(X;\FF_p)\) alone.

Richter and Sagave construct another strictly commutative integral model of the cochains, a commutative monoid in diagrams of complexes
indexed by finite sets and injections. They prove that its homotopy colimit is the \(E_\infty\)-algebra of cochains, and restate Mandell's
theorem for it \cite[Theorems 1.1 and~1.2]{RichterSagave2020}. In both cases strict commutativity is possible because the algebra lives in a
larger category than that of complexes of \(k\)-modules. Here the larger category is that of graded \(\Gamma_k(T)\)-modules, and the algebra
is the one that Grothendieck wrote down.

Forms with \(\sum X_i=p\) over the \(p\)-adic integers are the subject of a preprint of O.~Flynn-Connolly \cite{FlynnConnolly2025}, which its
author has withdrawn for the time being, to repair the proof of a lemma. The preprint compares them, as an \(E_\infty\)-algebra, with a subalgebra of the
\(p\)-adic cochains, and proposes in Remark~3.18 a similar comparison for Cartan's complex and its \((T)\)-adic filtration.
Theorem~\ref{thm:A}\ref{A2} is a comparison of this kind for the weight grading. We use nothing from the preprint. An earlier paper of the
same author studies which \(E_\infty\)-algebras over \(\FF_p\) are quasi-isomorphic to strictly commutative ones: the Steenrod operations are
the first obstructions, and such an algebra exists if and only if the higher Steenrod operations defined there vanish coherently
\cite[p.~1 and Theorem~A]{FlynnConnolly2026}. Remark~\ref{rem:polynomial} and the proof of Theorem~\ref{thm:B}\ref{B3} use only the operation
\(P^0\).

Other algebraic models that describe integral homotopy types under finiteness conditions are Ekedahl's simplicial models with numerical
functions \cite{Ekedahl2002}, which start from another idea of Grothendieck in \emph{Pursuing Stacks}, Karoubi's quasi-commutative cochains \cite{Karoubi2009}, To\"en's affine stacks over \(\ZZ\) \cite{Toen2020},
Horel's cosimplicial binomial rings \cite{Horel2024}, the derived binomial rings of Kubrak, Shuklin and Zakharov
\cite{KubrakShuklinZakharov2023}, Yuan's spherical cochains with a trivialized Frobenius \cite{Yuan2023} and Antieau's derived
\(\lambda\)-rings \cite{Antieau2023}. The last four give fully faithful functors, on nilpotent spaces of finite type in \cite{Horel2024} and
\cite[Theorem~1.4]{Antieau2023}, on connected ones in \cite{KubrakShuklinZakharov2023}, and on simply connected finite complexes in
\cite{Yuan2023}. The functor
\(\Cgr\) is not full, by Theorem~\ref{thm:B}\ref{B2}.

For the vanishing of maps out of modules of bounded weight, the nearest published result that we know is due to Nagpal and Snowden: over a
\(p\)-adically complete noetherian ring there are no nonzero maps, and no extensions of any degree, from a graded torsion module over the
divided-power algebra to a finitely presented graded module \cite[Theorem~1.5]{NagpalSnowden2017}. Proposition~\ref{prop:L} is a statement of this kind for the modules \(M\otimes_kS\), over
every \(k\).

Formula \eqref{eq:cartan} for all \(k\), the vanishing for complexes \(K\otimes_kS\), and the recovery of \(C^*(X;k)\) as a complex of
modules are contained in \cite[\S9, pp.~15--17]{Companion}, an AI-created companion, by Claude Opus 5.5 (Anthropic) at effort max, to an
AI-created book on cote~136 and other manuscripts of Grothendieck; it gives each statement with its place in the book. What is new here is the
recovery of \(C^*(X;k)\) as an \(E_\infty\)-algebra, and with it everything about homotopy types and operations.

\subsection{Authorship}

This paper was written by AI systems. The exact functor \(L\), the localizing subcategory generated by the modules of bounded weight, the
comparison of \(\Cgr(X)\) with \(C^*(X;k)\) as commutative algebras modulo bounded weights, Theorem~\ref{thm:B}\ref{B1},
Theorem~\ref{thm:C}\ref{C2} for automorphisms and Theorem~\ref{thm:C}\ref{C3} for automorphisms over \(\FF_2\) are due to GPT-6 Astra
(OpenAI), ChatGPT Pro mode, in research of November 2026, whose proofs Claude Opus 5.5 (Anthropic) at effort max checked. Claude Opus 5.6
(Anthropic) at effort max wrote the text and its proofs, and added the functor \(\Theta\) with its properties, parts \ref{B2} and \ref{B3} of
Theorem~\ref{thm:B}, part \ref{C1} of Theorem~\ref{thm:C} and the generality of its other parts, and Corollaries \ref{cor:kunneth}
and~\ref{cor:padic}. Claude Fable 5.2 (Anthropic) at effort max chose the result and checked the proofs, the citations and the statements
about the manuscript. Claude Opus 5.6 (Anthropic) at effort high checked them once more. No human has checked the paper.

\section{Forms, weights and cohomology}\label{sec:forms}

For a \(k\)-module \(M\) let \(\Gamma_k(M)=\bigoplus_{a\ge0}\Gamma^a_k(M)\) be its divided-power algebra. Let \(\Phi_n\) be the module of
functions \([n]=\{0,\dots,n\}\to k\). The characteristic functions \(X_0,\dots,X_n\) of the vertices form a basis of it, and
\(T=\sum_iX_i\) is the constant function~\(1\). Composition with monotone maps makes \(\Phi\) a simplicial \(k\)-module, and \(kT\) is a
constant submodule. Put \(\Psi=\Phi/kT\), and let \(dx\in\Psi\) be the class of \(x\in\Phi\). The forms of weight \(w\) and degree \(q\) are
\[
A^q_w=\Gamma^{w-q}_k(\Phi)\otimes_k\Lambda^q_k(\Psi)\qquad(0\le q\le w),
\]
and \(d\) is the derivation with \(d(x^{[a]})=x^{[a-1]}dx\) and \(d(dx)=0\) for \(x\in\Phi\). In this description of the algebra \(A\)
(scan~8) all the structure is visibly compatible with the simplicial operators, and \(A\) is an algebra over \(S=\Gamma_k(kT)\) because
\(dT=0\). Grothendieck's bidegree is \((w-q,q)\).

For infinite \(X\) the direct sum in \(\Cgr(X)=\bigoplus_wC_w(X)\) is taken after \(\Hom_{\sSet}(X,-)\). It only collects the parts of a
graded object.

Let \(\RHom(X,-)\) be the right derived functor of the left exact functor \(M\mapsto\Hom_{\sSet}(X,M)\) on simplicial \(k\)-modules. The
module \(\Hom_{\sSet}(X,M)\) is the limit of the modules \(M_n\) over the simplices \(\Delta^n\to X\), that is, over the opposite of the
category \(\Delta/X\) of simplices of \(X\). The restriction of simplicial modules to \((\Delta/X)^{\op}\) preserves injectives, since it has
an exact left adjoint. So \(\RHom(X,M)\) is the derived limit of \(M\) over \((\Delta/X)^{\op}\). For the constant module \(k\) this is the
complex of cochains, \(C^*(X;k)=\RHom(X,k)\).

\begin{proposition}[Cartan, Grothendieck]\label{prop:weights}
Let \(X\) be a simplicial set and \(w\ge0\). In the diagram of natural maps
\[
C_w(X)\longrightarrow\RHom(X,A_w)\longleftarrow\RHom(X,k\,T^{[w]})=C^*(X;k)
\]
the second map is an isomorphism in \(D(k)\), and the first is an isomorphism on \(H^i\) for \(i\le w\). For \(i>w\) one has
\(H^i(C_w(X))=0\). If \([x]_w\in H^i(C_w(X))\) is the class that corresponds to \(x\in H^i(X;k)\), for \(i\le w\), then
\[
[x]_w[y]_v=\tbinom{w+v}{w}[x\smile y]_{w+v},\qquad T^{[a]}[x]_w=\tbinom{w+a}{a}[x]_{w+a}.
\]
\end{proposition}

For \(k=\ZZ\) this is Cartan's theorem \cite[\S7]{Cartan1976}, which he deduces from his general theorem on cohomology theories
\cite[Th\'eor\`eme~1, p.~264]{Cartan1976} in the more general form of his \S6 \cite[pp.~268--269]{Cartan1976}. On scan~9 Grothendieck sketches the argument that follows: the complex \(A_w\) resolves
\(k\,T^{[w]}\), and all its terms except the last are acyclic, so that its sections compute a truncation of the cohomology. The first two
steps of the proof are also in \cite[pp.~438--439]{Hua125}, with a verification in Lean.

\begin{proof}
\emph{The complex \(A_w\) resolves \(k\,T^{[w]}\) on each simplex.} In the basis \(T,X_1,\dots,X_n\) of \(\Phi_n\) we have
\(A_n=S\otimes_kK_1\otimes_k\dots\otimes_kK_n\), where \(K_i\) is the complex \(\Gamma_k(X_i)\to\Gamma_k(X_i)\,dX_i\) with
\(X_i^{[a]}\mapsto X_i^{[a-1]}dX_i\). It is surjective with kernel \(k\). Hence \(k\,T^{[w]}\to A_{w,n}\) is a homotopy equivalence of
complexes of \(k\)-modules, and the sequence
\begin{equation}\label{eq:poincare}
0\to k\,T^{[w]}\to A^0_{w,n}\to A^1_{w,n}\to\dots\to A^w_{w,n}\to0
\end{equation}
is split exact. This gives the second isomorphism.

\emph{For \(q<w\) the simplicial module \(A^q_w\) is contractible} (scan~9). An \(n\)-simplex \(\sigma\) of \(\Delta^1\) is a monotone map
\([n]\to\{0,1\}\), hence a function on \([n]\) with values in \(k\), and \((f,\sigma)\mapsto\sigma f\) is a simplicial homotopy from
\(0\) to the identity of \(\Phi\), linear in \(f\). We apply \(\Gamma^{w-q}_k\), which sends the zero map to zero because \(w-q>0\), and
tensor with \(\Lambda^q_k(\Psi)\).

\emph{A simplicial module \(M\) with \(\pi_*(M)=0\) is acyclic for \(\Hom_{\sSet}(X,-)\).} Embed \(M\) in an injective simplicial module
\(I\). Then \(\pi_*(I)=0\): in the category of non-negative chain complexes, which is equivalent to that of simplicial modules, a cycle of
degree \(n\) is a map from \(k\) placed in degree \(n\), and it extends to the contractible complex \(k=k\) in degrees \(n+1\) and \(n\).
Hence \(\pi_*(I/M)=0\) as well. The surjection \(I\to I/M\) is a Kan fibration whose kernel has no homotopy, so every map \(X\to I/M\) lifts
to \(I\), and the first derived functor vanishes on \(M\). The higher ones vanish by induction, applied to \(I/M\).

\emph{Conclusion.} The terms \(A^q_w\) with \(q<w\) are acyclic for \(\Hom_{\sSet}(X,-)\). Therefore the quotient of \(A_w\) by its last term
\(A^w_w[-w]\) has the same cohomology under \(\Hom_{\sSet}(X,-)\) and under \(\RHom(X,-)\), and for \(A^w_w[-w]\) the comparison map is an
isomorphism on \(H^i\) for \(i\le w\). The five lemma gives the statement on the first map. There are no forms of weight \(w\) and degree
\(i>w\). Finally, \(S\to A_n\) is a map of algebras, so the maps of the proposition are multiplicative when \(w\) varies, and the two
formulas express that \(T^{[w]}T^{[v]}=\binom{w+v}{w}T^{[w+v]}\).
\end{proof}

For example, let \(x\) be the generator of \(H^1(\mathbf{RP}^2;\FF_2)\). Then \([x]_1[x]_1=2[x^2]_2=0\), although \(x^2\ne0\), but
\([x]_1[x]_2=3[x^2]_3\ne0\). Cartan observes that the binomial coefficients that occur in a given pair of degrees have no common divisor, so
that the products \([x]_w[y]_v\) determine \(x\smile y\) \cite[p.~271]{Cartan1976}. The next two sections do the same for the whole
\(E_\infty\)-structure.

\section{Modules of bounded weight}\label{sec:bounded}

\subsection{Conventions}

For \(n\ge0\) let \(S(-n)\) be the free graded \(S\)-module on a generator of weight \(n\), and \(k(-n)=S(-n)/S_{>0}S(-n)\) the module \(k\)
in weight \(n\). Then \(\Hom_{\cG}(S(-n),P)=P_n\), and
\begin{equation}\label{eq:tensor}
S(-n)\otimes_SS(-m)=S(-n-m),\qquad k(-n)\otimes_SS(-m)=k(-n-m).
\end{equation}
A module or complex \(P\) in \(\cG\) has \emph{bounded weight} if \(P_w\) is zero, respectively acyclic, for all large \(w\).

The complexes in \(\cG\), with the quasi-isomorphisms as weak equivalences and the surjections as fibrations, form a symmetric monoidal model
category, since \eqref{eq:tensor} reduces the pushout-product axiom to complexes of \(k\)-modules. So \(D(\cG)\) is a presentable stable
\(\infty\)-category with a symmetric monoidal structure that preserves colimits in each variable. The functor from complexes to \(D(\cG)\)
is lax symmetric monoidal \cite[Theorem~A.7]{NikolausScholze2018}; hence a commutative differential graded algebra in \(\cG\) defines a
commutative algebra in \(D(\cG)\), and a quasi-isomorphism of such algebras defines an equivalence. Limits of commutative algebras are formed
on the underlying objects \cite[Corollary~3.2.2.5]{LurieHA}. The functors \(D(\cG)\to D(k)\), \(P\mapsto P_w\), preserve limits and colimits,
and together they detect equivalences.

Let \(F\colon D(k)\to D(\cG)\) be the symmetric monoidal functor \(F(K)=K\otimes_kS\). As \(F(K)_w=K\,T^{[w]}\), it preserves limits and
colimits. It is fully faithful, because \(\RHom(F(K),P)=\RHom(K,P_0)\) and \(F(K')_0=K'\).

\subsection{Extraction of coefficients}

For \(P\) in \(\cG\) let \(L(P)\) be the quotient of the \(k\)-module \(\bigoplus_nP_n\) in which the class \(\overline{x}\) of
\(x\in P_n\) satisfies
\begin{equation}\label{eq:relations}
\overline{T^{[m]}x}=\tbinom{n+m}{n}\,\overline{x}\qquad(x\in P_n,\ m\ge0).
\end{equation}
A map \(P\to M\otimes_kS\) in \(\cG\) is a family of maps \(u_n\colon P_n\to M\) with \(u_{n+m}(T^{[m]}x)=\binom{n+m}{n}u_n(x)\). So
\(\Hom_{\cG}(P,M\otimes_kS)=\Hom_k(L(P),M)\), which says that \(L\) is left adjoint to \(M\mapsto M\otimes_kS\) on modules. It also follows
that \(L(M\otimes_kS)=M\), the class of \(xT^{[n]}\) being \(x\).

\begin{proposition}\label{prop:L}
The functor \(L\colon\cG\to\mathrm{Mod}_k\) is exact and vanishes on the modules of bounded weight. Hence
\[
\RHom_{D(\cG)}(P,K\otimes_kS)=\RHom_{D(k)}(L(P),K)
\]
for every complex \(P\) in \(\cG\) and every complex \(K\) of \(k\)-modules, and this is \(0\) if \(P\) has bounded weight.
\end{proposition}

The point is exactness. As a cokernel, \(L(P)\) depends on relations between all the weights. After localization at a prime \(p\) one cofinal
chain of weights is enough: every \(x\in P_n\) can be moved, without loss, to weight \(p^r-1\), because the binomial coefficient that appears
in \eqref{eq:relations} is then a unit. The weights \(p^r-1\) are used for the same reason in the proof of Grothendieck's binomial lemma in
\cite[\S73, pp.~414--415]{Hua125}.

\begin{proof}
An abelian group is zero if its localizations at all primes are zero, and \(L\) commutes with localization. So we may assume that all the
\(P_n\) are modules over \(\ZZ_{(p)}\) for a prime \(p\). Put \(N_r=p^r-1\). From \((1+t)^{p^r}\equiv1+t^{p^r}\) modulo \(p\) one gets
\begin{equation}\label{eq:unit}
\tbinom{p^r-1}{n}\equiv(-1)^n\pmod p\qquad(0\le n\le p^r-1),
\end{equation}
so \(\binom{N_r}{n}\) is a unit of \(\ZZ_{(p)}\). Consider the maps
\[
t_r\colon P_{N_r}\to P_{N_{r+1}},\qquad t_r(x)=\tbinom{N_{r+1}}{N_r}^{-1}\,T^{[N_{r+1}-N_r]}x .
\]
By \eqref{eq:relations} the classes of \(x\) and \(t_r(x)\) in \(L(P)\) agree, so there is a map \(\colim_rP_{N_r}\to L(P)\). In the
other direction we send \(x\in P_n\) to the class of \(\binom{N_r}{n}^{-1}T^{[N_r-n]}x\in P_{N_r}\) for any \(r\) with \(N_r\ge n\). This does
not depend on \(r\), by the identity \(\binom RN\binom Nn=\binom Rn\binom{R-n}{N-n}\) for \(R=N_{r+1}\) and \(N=N_r\). It respects
\eqref{eq:relations}, by the identity \(\binom Nn\binom{N-n}{m}=\binom N{n+m}\binom{n+m}{n}\) for \(N=N_r\). The two maps are inverse to each
other, hence
\[
L(P)=\colim_rP_{p^r-1}
\]
for \(p\)-local \(P\). The right-hand side is exact in \(P\), and it is \(0\) if \(P_w=0\) for all large \(w\).

Since \(L\) and its right adjoint are exact, they are adjoint on derived categories without further derivation. A complex of bounded
weight has cohomology of bounded weight, so \(L\) sends it to an acyclic complex.
\end{proof}

\begin{remark}\label{rem:ext}
Let \(M\) be a \(k\)-module and \(0\le i\le N\). The part \(P\) of \(S(-i)\) in weights at least \(N\) differs from \(S(-i)\) by a module of
bounded weight, so \(\RHom(P,M\otimes_kS)=\RHom(S(-i),M\otimes_kS)=M\), and
\[
\Ext^n_{\cG}(P,M\otimes_kS)=0\qquad(n>0).
\]
This is the statement that Grothendieck puts in a box on scan~265 (see also the corollary on scan~27). In the same way
\(\Hom_{\cG}(\omega_N(M),\omega_N(M'))=\Hom_k(M,M')\), which is his theorem on scans 23--25 that the functors \(\omega_N\) are fully faithful. He
derives it from a lemma on binomial coefficients (Th\'eor\`eme~1 on scan~23), of which a proof with a verification in Lean is in
\cite[\S73, pp.~414--415]{Hua125}. For \(P=k(-j)\) the vanishing is proved in \cite[Theorem~9.2, pp.~16--17]{Companion} by reduction to
\(\FF_p\) and \(\QQ\).
\end{remark}

\subsection{The quotient}

Let \(\cB\subset D(\cG)\) be the localizing subcategory generated by the modules \(k(-j)\), \(j\ge0\), that is, the smallest full stable
subcategory that contains them and is closed under colimits.

\begin{lemma}\label{lem:B}
The subcategory \(\cB\) has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every complex of bounded weight belongs to \(\cB\).
\item If \(B\in\cB\) and \(P\in D(\cG)\), then \(B\otimes_S^{\mathbf L}P\in\cB\).
\item If \(B\in\cB\) and \(K\in D(k)\), then \(\RHom(B,K\otimes_kS)=0\). The functor \(L\) vanishes on \(\cB\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a complex \(P\) in \(\cG\) let \(P_{\ge j}\) be the subcomplex of the elements of weight at least \(j\). If \(P_w\) is acyclic for
\(w>w_0\), then \(P\) is quasi-isomorphic to \(P/P_{\ge w_0+1}\), which is a finite iterated extension of the complexes
\(P_{\ge j}/P_{\ge j+1}=P_j\otimes_kk(-j)\) with \(j\le w_0\). These are in \(\cB\), because \(K\mapsto K\otimes_kk(-j)\) preserves colimits
and \(D(k)\) is the localizing subcategory generated by \(k\).

(ii) The derived tensor product preserves colimits in each variable, and \(D(\cG)\) and \(\cB\) are the localizing subcategories generated by
the \(S(-n)\) and by the \(k(-j)\). So the claim follows from \(k(-j)\otimes_SS(-n)=k(-j-n)\).

(iii) By Proposition~\ref{prop:L} both statements hold for \(k(-j)\), and they are preserved by colimits and by shifts.
\end{proof}

Let \(Q\colon D(\cG)\to D(\cG)/\cB\) be the quotient functor. As \(\cB\) is generated by a set of objects, \(Q\) has a fully faithful right
adjoint \(\iota\), whose image consists of the objects \(P\) with \(\RHom(B,P)=0\) for all \(B\in\cB\). By Lemma~\ref{lem:B}(ii) the
localization \(\iota Q\) is compatible with the tensor product. Hence \(D(\cG)/\cB\) has a symmetric monoidal structure for which \(Q\) is
symmetric monoidal and \(\iota\) is lax symmetric monoidal \cite[Example~2.2.1.7 and Proposition~2.2.1.9]{LurieHA}.

\begin{proposition}\label{prop:sigma}
The symmetric monoidal functor \(\sigma=Q\circ F\colon D(k)\to D(\cG)/\cB\) is fully faithful, and so is the functor
\(\CAlg(D(k))\to\CAlg(D(\cG)/\cB)\) that it induces. The unit map \(F(K)\to\iota\sigma(K)\) is an equivalence for every \(K\in D(k)\).
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:B}(iii) \(F(K')\) lies in the image of \(\iota\), which is the last statement. So
\(\Map(\sigma(K),\sigma(K'))=\Map(F(K),F(K'))=\Map(K,K')\). A fully faithful symmetric monoidal functor is fully faithful on commutative
algebras.
\end{proof}

On scan~273 Grothendieck notes the corresponding statement for a functor \(D^+(k)\to D^+(\cM_\omega)\), with the remark
\foreignlanguage{french}{``compatible avec multiplication''} and without proof.

\begin{remark}\label{rem:thick}
One cannot replace \(\cB\) by a condition on single elements. On scan~26 a graded module \(P\) is called negligible if every homogeneous
\(x\in P\) satisfies \(T^{[a]}x=0\) for all large \(a\), and these modules are said to form a thick subcategory. This holds if \(k\) contains
\(\QQ\), where the condition says that a power of \(T\) kills \(x\). It fails as soon as some prime \(p\) is not invertible in \(k\), for
instance for \(k=\ZZ\) and \(k=\FF_p\): the negligible modules are then not closed under extensions. Indeed let \(I=S_{>0}\). In the extension
\[
0\to I/I^2\to S/I^2\to S/I\to0
\]
the outer terms are negligible, being annihilated by \(I\). The part of \(I^2\) of weight \(p^i\) is spanned by the elements
\(\binom{p^i}{a}T^{[p^i]}\) with \(0<a<p^i\), and all these binomial coefficients are divisible by \(p\). So this part lies in
\(pk\,T^{[p^i]}\ne k\,T^{[p^i]}\), and \(T^{[p^i]}\cdot1\ne0\) in \(S/I^2\) for all \(i\ge1\). So the category by which one divides is the one
that the modules of bounded weight generate, and this is also the meaning of \(\tau_\omega\) in Theorem~\ref{thm:C}\ref{C3}.
\end{remark}

\begin{remark}\label{rem:notmonoidal}
The functor \(L\) is not monoidal. The natural map \(L(P\otimes_SP')\to L(P)\otimes_kL(P')\) sends the class of \(x\otimes y\), for \(x\) of
weight \(n\) and \(y\) of weight \(m\), to \(\binom{n+m}{n}\overline x\otimes\overline y\); on \(S(-1)\otimes_SS(-1)\) it is multiplication
by~\(2\). So the product on \(C^*(X;k)\) is not obtained by applying \(L\) to the algebra \(\Cgr(X)\). It comes from
Proposition~\ref{prop:sigma}.
\end{remark}

\section{The cochain algebra and its truncation}\label{sec:comparison}

\subsection{The diagonal truncation}

Let \(\Ddiag\subset D(\cG)\) be the full subcategory of the \(P\) with \(H^i(P_w)=0\) for all \(i>w\). By \eqref{eq:cartan} it contains the
algebras \(\Cgr(X)\).

\begin{lemma}\label{lem:diag}
The subcategory \(\Ddiag\) contains \(S\) and is closed under colimits, extensions and tensor products. Its inclusion into \(D(\cG)\) is
symmetric monoidal and has a lax symmetric monoidal right adjoint \(\delta\), with \((\delta P)_w=\tau^{\le w}(P_w)\).
\end{lemma}

For graded objects without an action of \(S\) this is one of the \(t\)-structures that Raksit uses, there called negative
\cite[Construction~3.3.2, p.~26]{Raksit2020}.

\begin{proof}
Closure under colimits and extensions can be checked in each weight. The objects \(S(-n)[-n]\) belong to \(\Ddiag\). Let \(\mathcal C\) be the
smallest full subcategory of \(D(\cG)\) that contains them and is closed under colimits and extensions. By
\cite[Proposition~1.4.4.11]{LurieHA} it is the connective part of a \(t\)-structure. So for every \(P\) there is a triangle
\(P'\to P\to P''\) with \(P'\in\mathcal C\) such that \(\RHom(S(-n)[-n],P'')=P''_n[n]\) has no cohomology in degrees \(\le0\), for all
\(n\). Thus \(H^i(P'_n)=0\) for \(i>n\) and \(H^i(P''_n)=0\) for \(i\le n\), which means that \(P'_n=\tau^{\le n}(P_n)\). If
\(P\in\Ddiag\), then \(P'=P\). Hence \(\mathcal C=\Ddiag\), and \(\delta P=P'\). The unit \(S\) is in \(\Ddiag\), and
\(S(-n)[-n]\otimes_SS(-m)[-m]=S(-n-m)[-n-m]\), so \(\Ddiag\) is closed under tensor products. The remaining statements are
\cite[Proposition~2.2.1.1 and Corollary~7.3.2.7]{LurieHA}.
\end{proof}

We put \(\Theta(K)=\delta(K\otimes_kS)\) for \(K\in D(k)\). If \(A\) is a commutative algebra in \(D(k)\), then \(\Theta(A)\) is one in
\(D(\cG)\), and \(\Theta(A)\to A\otimes_kS\) is a map of commutative algebras through which every map from a commutative algebra in
\(\Ddiag\) factors uniquely.

\begin{lemma}\label{lem:cone}
For every \(K\in D(k)\) the cofiber of \(\Theta(K)\to K\otimes_kS\) belongs to \(\cB\). Hence \(Q(\Theta(K))=\sigma(K)\).
\end{lemma}

\begin{proof}
The cofiber \(E\) has \(E_w=\tau^{>w}K\). So the graded module \(H^i(E)\) is \(0\) for \(i\le0\), and for \(i>0\) it is concentrated in the
weights \(0\le w<i\). Now \(E\) is the colimit of its truncations \(\tau^{\le m}E\), and each of these is a finite iterated extension of the
objects \(H^i(E)[-i]\), \(1\le i\le m\), which have bounded weight.
\end{proof}

The complex \(E\) itself need not have bounded weight. It is here that the localizing subcategory is needed, and that every complex \(K\) is
allowed.

\subsection{Proof of Theorem~\ref{thm:A}}

The algebra \(\Theta(A)\) sits between two adjunctions. Maps into it from an algebra in \(\Ddiag\) are maps into \(A\otimes_kS\), and maps
into \(A\otimes_kS\) can be computed modulo \(\cB\), where \(\Theta(A)\) and \(A\otimes_kS\) are the same. This gives \ref{A1}. For \ref{A2}
we resolve \(\Cgr(X)\) by its values on simplices, where the forms are quasi-isomorphic to \(S\), and use the computation in each weight.
This takes the place of the integration of forms in \cite{CenklPorter1982}.

\begin{proof}[Proof of \ref{A1}]
Let \(A\) and \(A'\) be commutative algebras in \(D(k)\). A lax symmetric monoidal right adjoint of a symmetric monoidal functor induces a
right adjoint on commutative algebras. Using this for \(\delta\) and for \(\iota\), together with Proposition~\ref{prop:sigma} and
Lemma~\ref{lem:cone}, we get
\begin{align*}
\Map\bigl(\Theta(A),\Theta(A')\bigr)&=\Map\bigl(\Theta(A),A'\otimes_kS\bigr)=\Map\bigl(\Theta(A),\iota\sigma(A')\bigr)\\
&=\Map\bigl(Q\Theta(A),\sigma(A')\bigr)=\Map\bigl(\sigma(A),\sigma(A')\bigr)=\Map(A,A').
\end{align*}
The composite takes \(\Theta(f)\) to \(f\), so it is inverse to the map induced by \(\Theta\). The same computation without products shows
that \(\Theta\) is fully faithful on \(D(k)\).
\end{proof}

\begin{proof}[Proof of \ref{A2}]
As a commutative algebra, \(C^*(X;k)\) is the limit in \(\CAlg(D(k))\) of the constant diagram \(k\) over \((\Delta/X)^{\op}\); its underlying
complex is \(\RHom(X,k)\). We compare with the usual \(E_\infty\)-structure in Lemma~\ref{lem:mandell}. Evaluation on the simplices of \(X\)
and the inclusions \(S\to A_n\) give maps of commutative algebras in \(D(\cG)\)
\begin{equation}\label{eq:zigzag}
\Cgr(X)\longrightarrow\lim_{\Delta^n\to X}A_n\longleftarrow\lim_{\Delta^n\to X}S=C^*(X;k)\otimes_kS .
\end{equation}
The arrow on the right is an equivalence because each \(S\to A_n\) is a quasi-isomorphism by \eqref{eq:poincare}, and the last equality holds
because \(F\) is symmetric monoidal and preserves limits. In weight \(w\) this is the diagram of Proposition~\ref{prop:weights}. So the
composite \(\Cgr(X)\to C^*(X;k)\otimes_kS\) is an isomorphism on \(H^i\) in the weights \(w\ge i\), and \(\Cgr(X)\) belongs to \(\Ddiag\).
Therefore the composite factors through an equivalence \(\Cgr(X)\simeq\Theta(C^*(X;k))\).

The construction is natural in \(X\). Indeed \(\Cgr\) is a functor on \(\sSet^{\op}\) whose value on \(\Delta^n\) is \(A_n\), and
the limit \(\lim_{\Delta^n\to X}A_n\) is the value at \(X\) of the right Kan extension of its restriction to
\(\Delta^{\op}\); the same holds for the constant functor \(S\). The maps in \eqref{eq:zigzag} are the unit of the Kan extension and the map
induced by \(S\to A\).
\end{proof}

\begin{proof}[Proof of \ref{A3}]
For \(A\) without cohomology in negative degrees, \(H^q(\Theta(A))=\omega_q(H^q(A))\) by construction. Conversely let \(P\) be a commutative
algebra with \(H^q(P)\cong\omega_q(M_q)\) for \(q\ge0\) and \(H^q(P)=0\) for \(q<0\). Then \(P\) belongs to \(\Ddiag\). The image of the
functor \(\sigma\) is closed under shifts, extensions and colimits, because \(\sigma\) is fully faithful and preserves colimits. As
\(\omega_q(M_q)\) and \(M_q\otimes_kS\) differ by a module of bounded weight, \(Q(H^q(P))=\sigma(M_q)\). The object \(P\) is the colimit of its
truncations \(\tau^{\le m}P\), and these are finite iterated extensions of the \(H^q(P)[-q]\) with \(0\le q\le m\). So \(Q(P)\) lies in the
image of \(\sigma\). As \(\sigma\) identifies \(D(k)\) with a full subcategory of \(D(\cG)/\cB\) that is closed under tensor products, there
is a commutative algebra \(A\) in \(D(k)\) with \(Q(P)\simeq\sigma(A)\). The unit of the localization is then a map of commutative algebras
\[
g\colon P\longrightarrow\iota Q(P)\simeq A\otimes_kS
\]
with cofiber in \(\cB\). The exact functor \(L\) vanishes on \(\cB\), so \(L(g)\) is an equivalence, and on \(H^q\) it is an isomorphism
\(v_q\colon M_q=L(H^q(P))\to H^q(A)\). The map \(H^q(g)\colon\omega_q(M_q)\to H^q(A)\otimes_kS\) corresponds to \(v_q\) under the adjunction,
which means that it sends \(m\,T^{[w]}\) to \(v_q(m)\,T^{[w]}\). Thus \(g\) is an isomorphism on \(H^q\) in the weights \(w\ge q\), and since
\(P\) is in \(\Ddiag\) it factors through an equivalence \(P\simeq\Theta(A)\).
\end{proof}

\subsection{Complements}

\begin{remark}\label{rem:formula}
As a complex of \(k\)-modules, \(C^*(X;k)\) can be read off directly: applying \(L\) to \(\Theta(C^*(X;k))\to C^*(X;k)\otimes_kS\) we see that
\[
L(\Cgr(X))=\Bigl(\bigoplus_wC_w(X)\Bigr)\Big/\Bigl(T^{[m]}x-\tbinom{w+m}{m}x\ :\ x\in C_w(X)\Bigr)
\]
is naturally quasi-isomorphic to \(C^*(X;k)\). As an \(E_\infty\)-algebra \(C^*(X;k)\) is the part of weight \(0\) of \(\iota Q(\Cgr(X))\).
\end{remark}

\begin{remark}\label{rem:rational}
Suppose that \(k\) contains \(\QQ\). Then \(S=k[T]\), and \(k(-j)\) is the cofiber of \(T\colon S(-j-1)\to S(-j)\). So the image of \(\iota\)
consists of the \(P\) for which all maps \(T\colon P_w\to P_{w+1}\) are equivalences, \(\sigma\) is an equivalence, and \(Q(P)\) corresponds to
\(P/(T-1)=\colim_wP_w\). For \(X\) with finitely many nondegenerate simplices \(\Cgr(X)/(T-1)\) is Sullivan's algebra, as on scan~12, and
Theorem~\ref{thm:A} becomes its comparison with \(C^*(X;k)\).
\end{remark}

\begin{remark}\label{rem:steenrod}
Let \(k=\FF_p\). The Steenrod operations of an \(E_\infty\)-algebra over \(\FF_p\) satisfy the Cartan formula, and on the commutative ring \(S\),
placed in degree \(0\), only \(P^0\) is nonzero; it is the \(p\)-th power map \cite[Corollaries 2.4 and~2.7, pp.~164--165]{May1970}. For the
algebra \(C^*(X;\FF_p)\otimes S\) this gives
\[
P^i\bigl(x\otimes T^{[w]}\bigr)=P^i(x)\otimes\bigl(T^{[w]}\bigr)^p=\frac{(pw)!}{(w!)^p}\,P^i(x)\otimes T^{[pw]},
\]
which is \(0\) for \(w>0\), since the multinomial coefficient is divisible by \(p!\). So all operations vanish on classes of positive weight.
This agrees with the strict commutativity of \(\Cgr(X)\), whose classes of positive degree have positive weight. It also agrees with the
formula of Cenkl and Porter for \(\Sq^i(x)\): there \(x\) is represented by cocycles of two weights \(v\) and \(w\), and \(\Sq^i(x)\) appears
with the factor \(\binom{v+w}{v}\) \cite[Corollary, p.~12]{CenklPorter1982}, which is even for \(v=w>0\). The operations on
\(H^*(X;\FF_p)\) appear in weight \(0\) of \(\iota Q(\Cgr(X))=C^*(X;\FF_p)\otimes S\). In particular \(C^*(X;\FF_p)\) is not the algebra that one gets from \(\Cgr(X)\)
by forgetting the weights: the functor \(P\mapsto\bigoplus_wP_w\) does not vanish on \(\cB\), and does not factor through \(Q\).
\end{remark}

\begin{remark}\label{rem:polynomial}
The divided powers of \(T\) are essential. If \(S\) is replaced by the polynomial ring \(\FF_p[T]\), then \(\Theta(C^*(X;\FF_p))\) is
replaced by the filtered algebra \(\bigoplus_w\tau^{\le w}C^*(X;\FF_p)\,T^w\). The substitution \(T=1\) is exact on graded
\(\FF_p[T]\)-modules and multiplicative, and it takes this algebra to \(C^*(X;\FF_p)\). So a strictly commutative model over \(\FF_p[T]\) would
give one of \(C^*(X;\FF_p)\). If \(H^i(X;\FF_p)\ne0\) for some \(i>0\), there is none: the operation \(P^0\) is the identity on the cohomology
of \(X\), and it vanishes in the positive degrees of a strictly commutative algebra, where only the \(p\)-th powers remain (see the proof of
Theorem~\ref{thm:B}\ref{B3}).
\end{remark}

On scan~14 Grothendieck says that he has not developed a K\"unneth formula for \(\Cgr(X\times Y)\), since \(\Cgr(X)\) and \(\Cgr(Y)\) can
probably not be assumed flat over \(S\). With the derived tensor product, and up to modules that are generated by those of bounded weight,
there is one.

\begin{corollary}\label{cor:kunneth}
Let \(X\) be a simplicial set whose integral homology groups are finitely generated. Then for every simplicial set \(Y\) and every commutative
ring \(k\) the cofiber of the product map
\[
\Cgr(X;k)\otimes_S^{\mathbf L}\Cgr(Y;k)\longrightarrow\Cgr(X\times Y;k)
\]
belongs to \(\cB\).
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:A}\ref{A2} and Lemma~\ref{lem:cone} the functor \(Q\) turns this map into the image under \(\sigma\) of the product map
\(C^*(X;k)\otimes_k^{\mathbf L}C^*(Y;k)\to C^*(X\times Y;k)\). The latter is an equivalence. Indeed the chains of \(X\) are homotopy
equivalent to a complex \(R\) of finitely generated free abelian groups in degrees \(\ge0\). The complex \(R^\vee=\Hom(R,\ZZ)\) consists of
free abelian groups. Such a complex is \(K\)-flat over \(\ZZ\): the cone of a \(K\)-projective resolution of it by free abelian groups is an
acyclic complex of free abelian groups, hence contractible. So
\(R^\vee\otimes k\) is \(K\)-flat over \(k\), and
\((R^\vee\otimes k)\otimes_kC^*(Y;k)=\Hom(R,C^*(Y;k))\), because \(C^*(Y;k)\) lives in degrees \(\ge0\) and only finitely many \(R_i\)
contribute to each degree.
\end{proof}

\section{Homotopy types}\label{sec:homotopy}

\subsection{Proof of Theorem~\ref{thm:B}, parts \ref{B1} and \ref{B2}}

Mandell works with the category of algebras over a cofibrant \(E_\infty\)-operad \(\cE\) in complexes of abelian groups, and with an
\(\cE\)-algebra structure on the normalized cochains that is natural in the simplicial set \cite[p.~217]{Mandell2006}. The following lemma
allows us to use his theorems for \(\CAlg(D(\ZZ))\).

\begin{lemma}\label{lem:mandell}
Inverting the quasi-isomorphisms of \(\cE\)-algebras gives the \(\infty\)-category \(\CAlg(D(\ZZ))\), and the functor \(X\mapsto C^*(X;\ZZ)\)
that Mandell's cochains define is equivalent to \(X\mapsto\lim_{\Delta^n\to X}\ZZ\).
\end{lemma}

\begin{proof}
The first statement is a case of Hinich's rectification theorem \cite[Theorem~4.1.1]{Hinich2015}. We apply it to a simplicial
\(E_\infty\)-operad \(\mathcal O\) whose spaces are Kan complexes, for example the Barratt--Eccles operad; its \(\infty\)-operad is the
commutative one, because the spaces are contractible. We also need a quasi-isomorphism from \(\cE\) to the chains of \(\mathcal O\). It exists
because \(\cE\) is cofibrant and the chains of \(\mathcal O\) map to the commutative operad by a surjective quasi-isomorphism. The theorem asks
that \(\cE\) be homotopically sound \cite[2.4.3 and~2.4.6]{Hinich2015}. It is: a cofibrant operad is admissible \cite[2.3.2]{Hinich2015}, and it
is a retract of an operad obtained by attaching free generators, whose complexes of operations are semi-free, hence cofibrant, over the group
rings of the symmetric groups. Let \(N\) be the functor to \(\CAlg(D(\ZZ))\)
defined by Mandell's cochains. The map \(N(X)\to\lim_{\Delta^n\to X}N(\Delta^n)\) is an equivalence, since it is one on the underlying
complexes. Every \(N(\Delta^n)\) is equivalent to \(N(\Delta^0)=\ZZ\), which is an initial object of \(\CAlg(D(\ZZ))\). So the restriction of
\(N\) to \(\Delta^{\op}\) is the constant functor \(\ZZ\).
\end{proof}

\begin{proof}[Proof of \ref{B1} and \ref{B2}]
A weak equivalence of simplicial sets induces a quasi-isomorphism on \(\Cgr\), by \eqref{eq:cartan}. Conversely, if \(\Cgr(X;\ZZ)\) and
\(\Cgr(Y;\ZZ)\) are quasi-isomorphic as commutative differential graded algebras in \(\cG\), they are equivalent in \(\CAlg(D(\cG))\). By
Theorem~\ref{thm:A} the \(E_\infty\)-algebras \(C^*(X;\ZZ)\) and \(C^*(Y;\ZZ)\) are then equivalent, and \(X\) and \(Y\) are weakly equivalent
by Mandell's Main Theorem \cite[p.~213]{Mandell2006}.

For \ref{B2}, Theorem~\ref{thm:A} identifies the target of the map with the set of maps from \(C^*(Y;\ZZ)\) to \(C^*(X;\ZZ)\) in the homotopy
category of \(E_\infty\)-algebras. Mandell constructs a natural retraction from this set to \([X,Y]\) \cite[Theorem~0.1, p.~214]{Mandell2006},
and shows that for \(X=S^2\) and \(Y=S^3\), where \([X,Y]\) has one element, the set is uncountable \cite[p.~216]{Mandell2006}.
\end{proof}

\subsection{Virtual de Rham complexes, and part \ref{B3}}\label{ssec:virtual}

On scan~13 Grothendieck defines a \emph{virtual de Rham complex} over \(k\) as a commutative differential graded algebra \(C\) in \(\cG\) with
the formal properties of \(\Cgr(X)\): the part \(C^q_w\) is zero unless \(0\le q\le w\); there are divided powers on the ideal of elements of positive
weight, compatible with those of \(S\) and with \(d(x^{[n]})=x^{[n-1]}dx\); and \(H^q(C)\cong\omega_q(M_q)\) for all \(q\), with \(k\)-modules
\(M_q\). As usual, the divided powers are those of elements of even degree. The conditions in his question for \(k=\ZZ\) are \(M_0=\ZZ\),
\(M_1=0\), and that all \(M_q\) are finitely generated. By Theorem~\ref{thm:A}\ref{A3} a virtual complex \(C\) is equivalent to \(\Theta(A)\)
for a unique \(E_\infty\)-algebra \(A\) over \(k\), with \(H^q(A)=M_q\).

The cohomology algebra of \(\Cgr(S^n)\) corresponds in this way to the cohomology algebra of \(S^n\), which is strictly commutative. The proof of
part~\ref{B3} compares the operation \(\Sq^0\) on it, which vanishes in positive degrees, with \(\Sq^0\) on the cohomology of a space, which is
the identity (compare \cite[p.~1]{FlynnConnolly2026}).

\begin{proof}[Proof of \ref{B3}]
Let \(E=\ZZ\oplus\ZZ e\) with \(e\) of degree \(n\), \(e^2=0\) and zero differential, and let
\[
V(n)=S\oplus\omega_n(\ZZ)\,e\ \subset\ E\otimes S .
\]
By Proposition~\ref{prop:weights} this is the cohomology algebra of \(\Cgr(S^n;\ZZ)\). It is a virtual de Rham complex with \(M_0=M_n=\ZZ\) and
all other \(M_q=0\). To define the divided powers, let \(\gamma_m\) denote those of \(S_{>0}\). If \(n\) is even, put
\[
\gamma_m(s+j)=\gamma_m(s)+\gamma_{m-1}(s)\,j\qquad(s\in S_{>0},\ j\in\omega_n(\ZZ)\,e,\ m\ge1).
\]
Since \(j^2=0\) and \(s\,\gamma_{m-1}(s)=m\,\gamma_m(s)\), the axioms for \(V(n)\) follow from those for \(S\). If \(n\) is odd, all elements of
even degree are in \(S\).

The inclusion \(V(n)\to E\otimes S\) is an isomorphism on \(H^i\) in the weights \(w\ge i\), and \(V(n)\) belongs to \(\Ddiag\). Hence
\(V(n)\simeq\Theta(E)\). Suppose that \(V(n)\simeq\Cgr(X;\ZZ)\) in \(\CAlg(D(\cG))\) for a simplicial set \(X\). By Theorem~\ref{thm:A} there is
an equivalence \(C^*(X;\ZZ)\simeq E\) of \(E_\infty\)-algebras. As \(\FF_2\) is a perfect complex over \(\ZZ\), tensoring with it gives
\(C^*(X;\FF_2)\simeq E\otimes\FF_2\). The
operation \(\Sq^0\) is the identity on the cohomology of every simplicial set \cite[Proposition~8.1, p.~200]{May1970}. On the
cohomology of a strictly commutative differential graded algebra over \(\FF_2\) it is zero in positive degrees, because the action of the
\(E_\infty\)-operad factors through the augmentation and leaves only the squares \(x\mapsto x^2=\Sq^{|x|}(x)\)
\cite[Definitions~2.2, p.~161]{May1970}. This is a contradiction, since \(H^n(E\otimes\FF_2)\ne0\) and \(n>0\).
\end{proof}

The argument excludes \(V(1)\) as well. By \ref{B2} the functor from nilpotent homotopy types of finite type to Grothendieck's derived category
of virtual complexes is faithful, since that category maps to the homotopy category of \(\CAlg(D(\cG))\), and by \ref{B1} it distinguishes
nonequivalent spaces. We do not know whether it is full: the additional maps of \(E_\infty\)-algebras in \ref{B2} need not come from maps of
virtual complexes with their divided powers.

\subsection{\texorpdfstring{\(p\)}{p}-adic homotopy types}

With coefficients in an algebraic closure of \(\FF_p\) there is no loss on maps.

\begin{corollary}\label{cor:padic}
Let \(p\) be a prime. The functor \(X\mapsto\Cgr(X;\overline{\FF}_p)\), from the homotopy category of connected \(p\)-complete nilpotent spaces
of finite \(p\)-type to the opposite of the homotopy category of \(\CAlg(D(\cG))\), is fully faithful.
\end{corollary}

\begin{proof}
For \(C^*(X;\overline{\FF}_p)\) and \(E_\infty\)-algebras over \(\overline{\FF}_p\) this is the Main Theorem of \cite{Mandell2001}. We apply
Theorem~\ref{thm:A} with \(k=\overline{\FF}_p\); Lemma~\ref{lem:mandell} holds over every \(k\), with the same proof.
\end{proof}

\section{Cohomology operations}\label{sec:operations}

\subsection{The Steenrod operations are determined}

\begin{proof}[Proof of Theorem~\ref{thm:C}\ref{C1}]
By Theorem~\ref{thm:A} the given equivalence comes from an equivalence \(C^*(X;\FF_p)\simeq C^*(Y;\FF_p)\) of \(E_\infty\)-algebras. The
Steenrod operations on the cohomology of an \(E_\infty\)-algebra over \(\FF_p\) are natural, and for the algebra of cochains of a simplicial
set they are the usual ones \cite[\S\S2 and~8]{May1970}.
\end{proof}

\subsection{Endomorphisms of the simplicial algebra of forms}

Let \(\widehat A^q=\prod_{w\ge q}A^q_w\). In simplicial degree \(n\) there are no forms of degree \(q>n\), so \(\widehat A\) is the direct sum of
the \(\widehat A^q\) in each simplicial degree. Let \(\widehat Z^i\subset\widehat A^i\) be the simplicial submodule of cocycles. We write
\([X,M]\) for the homotopy classes of maps from \(X\) to a simplicial module \(M\).

Cartan determines the homotopy groups of the cocycles in \(\bigoplus_wA_w\), for \(k=\ZZ\), from the sequences \eqref{eq:cocycles} below
\cite[p.~270]{Cartan1976}. We need his result for \(\widehat A\) and all \(k\), and as a statement on homotopy types. That
\(\Lambda^i_k(\Psi)\), the module of forms of weight and degree \(i\), is an Eilenberg--MacLane object of type \((k,i)\) is also in
Grothendieck's notes (scans 227--229).

\begin{lemma}\label{lem:cocycles}
Let \(X\) be a simplicial set and \(i\ge0\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(H^i(\Hom_{\sSet}(X,\widehat A))=[X,\widehat Z^i]\).
\item The normalized chain complex of \(\widehat Z^i\) is chain homotopy equivalent to the module \(\widehat S_{\ge i}\) placed in degree~\(i\).
For \(i\ge1\) the connecting map \(\pi_i(\widehat Z^i)\to\pi_{i-1}(\widehat Z^{i-1})\) of the exact sequence
\begin{equation}\label{eq:cocycles}
0\to\widehat Z^{i-1}\to\widehat A^{i-1}\xrightarrow{\ d\ }\widehat Z^i\to0
\end{equation}
is injective, and identifies \(\pi_i(\widehat Z^i)\) with the part \(\widehat S_{\ge i}\) of \(\widehat S_{\ge i-1}\).
\end{enumerate}
\end{lemma}

\begin{proof}
All statements are assembled from the single weights. Let \(Z^i_w\subset A^i_w\) be the cocycles of weight \(w\), so that
\(\widehat Z^i=\prod_{w\ge i}Z^i_w\). By \eqref{eq:poincare} the sequences \(0\to Z^{i-1}_w\to A^{i-1}_w\to Z^i_w\to0\), for \(1\le i\le w\), are
exact and split in each simplicial degree, and \(Z^0_w=k\,T^{[w]}\) is constant. The middle term is contractible, as shown in the proof of
Proposition~\ref{prop:weights}. Hence \(\pi_*(Z^i_w)\) is \(k\) in degree \(i\), and zero elsewhere. As the terms of \(Z^i_w\) are
projective \(k\)-modules, its normalized complex is homotopy equivalent to \(k\) in degree~\(i\). Taking products over \(w\ge i\) we get the
first statement of (ii). For the second, \(d\) vanishes on the factor \(A^{i-1}_{i-1}\) of \(\widehat A^{i-1}\), and on the other factors the
connecting map is an isomorphism.

For (i) let \(i\ge1\). The surjection \(d\colon\prod_{w\ge i}A^{i-1}_w\to\widehat Z^i\) is a Kan fibration with contractible source. So a map
\(X\to\widehat Z^i\) lifts to a form of degree \(i-1\) if and only if it is homotopic to \(0\). For \(i=0\) both sides are
\(\Hom(\pi_0(X),\widehat S)\).
\end{proof}

By the lemma \(\widehat Z^i\) is an Eilenberg--MacLane object of type \((\widehat S_{\ge i},i)\), and the cohomology of
\(\Hom_{\sSet}(X,\widehat A)\) in degree \(i\) is \(H^i(X;\widehat S_{\ge i})\).

Now let \(\varphi\) be as in Theorem~\ref{thm:C}\ref{C2}. It cannot lower the degree of a form. Its components that raise the degree are
\(k\)-linear maps between Eilenberg--MacLane objects of different degrees, and we shall see that such maps are null-homotopic. The component
that preserves the degree is determined by its effect on homotopy groups, which the sequences \eqref{eq:cocycles} reduce to degree \(0\).

\begin{proof}[Proof of Theorem~\ref{thm:C}\ref{C2}]
A form of degree \(q\) on the \(n\)-simplex is a finite sum of forms \(f\,dX_{i_1}\cdots dX_{i_q}\) with \(f\in\widehat A^0_n\). As \(\varphi\)
is multiplicative and commutes with \(d\), its image is a sum of terms \(\varphi(f)\,d\varphi(X_{i_1})\cdots d\varphi(X_{i_q})\), which have no
components of degree less than \(q\). So \(\varphi=\sum_{j\ge0}\varphi^{(j)}\), where \(\varphi^{(j)}\) raises the degree by \(j\). Each
\(\varphi^{(j)}\) is \(k\)-linear and commutes with the simplicial operators. Comparing components in \(\varphi d=d\varphi\) we see that it
commutes with \(d\). Hence it restricts to maps of simplicial \(k\)-modules \(\varphi^{(j)}\colon\widehat Z^i\to\widehat Z^{i+j}\).

Let \(j>0\). By Lemma~\ref{lem:cocycles}(ii) the map that \(\varphi^{(j)}\) induces on normalized chain complexes is, up to chain homotopy, a
map from a complex concentrated in degree \(i\) to a complex concentrated in degree \(i+j\), and therefore null-homotopic. Chain homotopies
correspond to simplicial homotopies \cite[Satz~3.31, p.~225]{DoldPuppe1961}. So \(\varphi^{(j)}\) induces the zero map
\([X,\widehat Z^i]\to[X,\widehat Z^{i+j}]\).

For \(j=0\) the same lemma shows that \(\varphi^{(0)}\colon\widehat Z^i\to\widehat Z^i\) is determined up to homotopy by the map it induces on
\(\pi_i(\widehat Z^i)=\widehat S_{\ge i}\). The sequences \eqref{eq:cocycles} are preserved by \(\varphi^{(0)}\), so this map is the restriction
of the map on \(\pi_0(\widehat Z^0)\). Here \(\widehat Z^0\) is the constant simplicial module \(\widehat S=\widehat A_0\), on which
\(\varphi^{(0)}\) is \(u\). Hence \(u\) maps \(\widehat S_{\ge i}\) to itself, and \(\varphi^{(0)}\) acts on
\([X,\widehat Z^i]=H^i(X;\widehat S_{\ge i})\) through \(u\).

A cohomology class of \(\Hom_{\sSet}(X,\widehat A)\) is represented by a family of cocycles \(z^i\colon X\to\widehat Z^i\), \(i\ge0\). The component
of degree \(m\) of \(\varphi(z)\) is the sum of \(\varphi^{(0)}(z^m)\) and of the coboundaries \(\varphi^{(m-i)}(z^i)\) for \(i<m\).
\end{proof}

With direct sums in place of products, the proof applies to the endomorphisms of \(A=\bigoplus_wA_w\). For \(X_i\mapsto NX_i\) with an
integer \(N\) the statement is due to Cartan, who uses it to separate the weights \cite[pp.~270--271]{Cartan1976}.

\begin{example}\label{ex:parity}
There are automorphisms that do not respect the degree. Let \(k=\FF_2\), and let \(U_r=X_0+\dots+X_r\in\Phi_n\) for \(0\le r<n\). Together with
\(T\) they form a basis of \(\Phi_n\), and a monotone map takes \(U_r\) to one of the functions \(U_s\), to \(T\), or to \(0\). (These
coordinates are Grothendieck's, scans 196--198; compare \cite[\S2.1]{Kageyama2022}.) Put
\[
\varphi\bigl(U_r^{[a]}\bigr)=U_r^{[a]}+a\,U_r^{[a-1]}\,dU_r,\qquad\varphi(dU_r)=dU_r,\qquad\varphi\bigl(T^{[a]}\bigr)=T^{[a]} .
\]
This is compatible with products: for \(a,b\ge1\), the coefficients of \(U_r^{[a+b-1]}dU_r\) in \(\varphi(U_r^{[a]}U_r^{[b]})\) and in
\(\varphi(U_r^{[a]})\varphi(U_r^{[b]})\) differ by
\[
(a+b)\tbinom{a+b}{a}-a\tbinom{a+b-1}{b}-b\tbinom{a+b-1}{a}=2\,\frac{(a+b-1)!}{(a-1)!\,(b-1)!}\equiv0\pmod2 .
\]
It also commutes with \(d\) and with the simplicial operators, and \(\varphi^2=\id\). On \(\Delta^2\) it moves the cocycle
\(z=d\bigl(U_0U_1^{[2]}\bigr)=U_1^{[2]}dU_0+U_0U_1dU_1\) to \(z+U_1\,dU_0\,dU_1\). As \(u=\id\), Theorem~\ref{thm:C}\ref{C2} says that
\(\varphi\) acts as the identity on the cohomology of every \(X\).
\end{example}

Grothendieck classifies the homomorphisms between simplicial algebras of this kind on scans 162--172, and the automorphisms of the completed
algebra \(\widehat A\) on scans 174--180; the calculations are on scans 184--212. (From scan 164 on these notes are on the even-numbered scans; the odd ones show typed pages of
another text.) If \(2\) is not
a zero divisor in \(k\), all automorphisms respect the degree of forms, and he concludes on scan~180 that they give only the evident operations: \(X_i\mapsto\lambda X_i\) acts on
\(H^i(X;k)\,T^{[i]}\) as \(\lambda^i\). In general the automorphisms are generated by those that respect the degree and by a group of
automorphisms like the one above, whose elements send \(X_0^{[a]}\) to \(X_0^{[a]}+B_a\,dX_0\) with \(2B_a=0\); for a statement with these
groups see \cite[p.~20]{Companion}. The latter fix \(\widehat S\), because \(X_0\) restricts to \(T\) and \(dX_0\) to \(0\) on a vertex. So by
the theorem they act as the identity on cohomology, and the former act through the substitutions \(u\).

\subsection{Natural endomorphisms in the quotient}

On scan~182 Grothendieck passes to the quotient category \(\cM_\omega\), forgets the degree of forms, and asks for the automorphisms of the
resulting functor. Let \(\cN\subset\cG\) be the smallest Serre subcategory that is closed under direct sums and contains the modules of bounded
weight, and let \(\tau_\omega\colon\cG\to\cM_\omega=\cG/\cN\). The functor \(L\) is exact, preserves colimits and vanishes on modules of bounded
weight; so it vanishes on \(\cN\), and \(L=\overline L\,\tau_\omega\) with an exact functor \(\overline L\) on \(\cM_\omega\). We use
\(\overline L\) to turn a natural endomorphism into a natural transformation between functors of cochains, where there is no choice.

\begin{proof}[Proof of Theorem~\ref{thm:C}\ref{C3}]
The functor \(\tau_\omega\) commutes with direct sums. So a natural endomorphism \(\varphi\) of
\(\tau_\omega\Cgr(X)=\bigoplus_q\tau_\omega\Cgr^q(X)\) that commutes with \(d\) has components
\(\tau_\omega\Cgr^q(X)\to\tau_\omega\Cgr^{q+j}(X)\), natural in \(X\), which for each \(j\in\ZZ\) form a map of complexes, up to signs,
\[
\varphi^{(j)}\colon\tau_\omega\Cgr(X)\longrightarrow\tau_\omega\Cgr(X)[j].
\]
We apply \(\overline L\). By Remark~\ref{rem:formula} this gives a natural transformation \(C^*(-;k)\to C^*(-;k)[j]\) of functors from
\(\sSet^{\op}\) to \(D(k)\). As \(C^*(-;k)\) is the right Kan extension of its restriction to \(\Delta^{\op}\), the transformation is determined
by this restriction, which is a natural transformation between the constant functors \(k\) and \(k[j]\). The category \(\Delta^{\op}\) has an
initial object, hence a contractible classifying space, and such transformations are maps \(k\to k[j]\) in \(D(k)\). There are none except
\(0\) for \(j\ne0\), because \(\Ext^j_k(k,k)=0\), and for \(j=0\) they are the elements \(c\) of \(k\). So \(\overline L(\varphi)\) acts on
\(H^*(X;k)\) as multiplication by \(c\), for all \(X\).

It remains to go back to \(\cM_\omega\). By Proposition~\ref{prop:weights} \(H^q(\tau_\omega\Cgr(X))=\tau_\omega(H^q(X;k)\otimes_kS)\). For
\(N\in\cN\) and a \(k\)-module \(M'\) the groups \(\Hom_{\cG}(N,M'\otimes_kS)\) and \(\Ext^1_{\cG}(N,M'\otimes_kS)\) vanish by
Proposition~\ref{prop:L}. Therefore
\[
\Hom_{\cM_\omega}\bigl(\tau_\omega(M\otimes_kS),\tau_\omega(M'\otimes_kS)\bigr)=\Hom_{\cG}(M\otimes_kS,M'\otimes_kS)=\Hom_k(M,M'),
\]
and the bijection is given by \(\overline L\). So \(\varphi\) itself acts as multiplication by \(c\). If \(\varphi\) respects the unit, then
\(c=1\).
\end{proof}

The proof uses neither the multiplicativity of \(\varphi\) nor any restriction on \(k\). In the same way one sees that the functor
\(X\mapsto Q(\Cgr(X;k))\) to commutative algebras in \(D(\cG)/\cB\) has no natural endomorphism except the identity, since \(k\) is initial in
\(\CAlg(D(k))\). The Steenrod operations belong to the \(E_\infty\)-structure of each algebra \(C^*(X;\FF_p)\), and \(\Cgr(X;\FF_p)\) contains
them in that form.

\end{document}